\documentclass[11pt]{article}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\hypersetup{pdftitle={Five click labels identify a modular qubit and constrain its hidden clock},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\tr}{\operatorname{tr}}\newcommand{\id}{\mathrm{id}}
\newcommand{\E}{\mathbb E}

\newcommand{\ip}[2]{\langle #1,#2\rangle_S}
\newcommand{\one}{\mathbf1}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\pos}{\succeq0}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\T}{\mathcal T}
\newcommand{\D}{\mathcal D}

\title{Five click labels identify a modular qubit\\and constrain its hidden clock}
\author{Mark Gladden - Astra 6.2\\{\small EQP.ai research laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Inspect a stationary click record at a stationary observation time, and record the labels on either side of a silent interval. For a finite faithful quantum instrument in which each observed channel and the no-count evolution are self-adjoint for the KMS inner product, a rational five-label table determines a two-level subsystem, its stationary population ratio $4:1$, and the active input and output rays of every click. It does not determine the waiting times. The table is a vertex of a tetrahedron of attainable cut tables. On the entire face the marked silent-window curve has four uniquely determined positive exponential spectra. Given a positive floor for the recorded hazard, we derive the least achievable ceiling from their shifted moments and give a reversible realization attaining it. Three time samples admit an exact feasibility test on the face. Away from it we prove a dimension-independent exclusion bound from two measured defects of near orthogonality and two affine residuals. An example fails the mixed-label test while all five diagonal tests and the aggregate test on the same three samples pass. The conclusions concern a trusted reversal convention and population probabilities, not device-independent certification or identification of the hidden clock.
\end{abstract}

\section{What can be inferred from a pause?}
Suppose a detector shows one of five lights at each click. There are no chosen settings. Rather than beginning at a click, begin at a stationary time: which light last appeared, which appears next, and does the same pair straddle a silent interval of duration $t$? The distinction matters. A sector that almost never contains the observer's chosen time can contribute nearly every click. Conversely, time sampling lets the past and future be compared at one hidden equilibrium state without conditioning on its hazard.

We study three inverse questions. Which reversible hidden mechanisms can realize a prescribed record? When do the data force part of \emph{every} such mechanism? And can click rates be bounded when the hidden motion between clicks is unconstrained? Section~\ref{sec:models} gives necessary Gram tests and a full-law converse for a specific Poisson family. Sections~\ref{sec:face}--\ref{sec:instrument} exhibit a five-label table whose effects and post-click states are rigid up to a spectator. Sections~\ref{sec:spectral}--\ref{sec:grid} characterize one-gap observations on the face containing that table. Section~\ref{sec:off} gives an error-aware test without imposing the face exactly. Appendix~\ref{app:equilibrium} quantifies what fails if microscopic parity, or the physical interpretation of the marks, changes.

KMS symmetry is an assumption on the \emph{observed channels}, not a property inferred from the movie running equally well backwards. KMS-symmetric semigroups and inequivalent detailed-balance conditions are studied in \cite{fagnola}. Positive-matrix Grams and their separation from nonnegative-vector Grams are established objects \cite{laurent,frenkel}. Rate mixtures from equilibrium killing and the corresponding stationary versus entrance-time bias are classical \cite{aldous}. Extremal correlation matrices can also force an operator algebra in a Gram factorization \cite{prakash}; that result concerns normalized correlation data and Clifford relations, rather than the weighted effects and time evolution here. Our use of the cut Gram rests on a converse: five next-click effects force the algebra that each no-count Kraus operator must respect. In particular a decomposition of a probability table as a mixture is \emph{not} taken as evidence of a pre-existing label on a hidden sector.

\section{The cut observable and three realization classes}\label{sec:models}
Consider simple, locally finite stationary records of finite positive intensity with a previous and next event almost surely; at a typical event, gaps to the next event are strictly positive. Repeated copies of a label count as distinct clicks. A finite-dimensional Heisenberg instrument consists of rate-valued completely positive maps $J_i$ and a strongly continuous completely positive subunital no-count semigroup $N_t=e^{t\D}$. Unobserved transitions may be included in $\D$. The total generator $\D+\sum J_i$ is unital in the generator sense and preserves a faithful density $\rho$. Write $S=\sqrt\rho$ and $\ip XY=\tr(SX^\dagger S Y)$. We assume $J_i$ and $N_t$ are individually self-adjoint in this pairing. No arbitrary Hamiltonian precession is removed unless it is invisible to the relevant effects. In the smaller modular-covariant class the same maps also commute with $X\mapsto\rho^{is}X\rho^{-is}$ at every $s$.

Let $H_{ij}(t)$ be the unconditional probability of last label $i$ before zero, no event in $(0,t)$, and next label $j$ after $t$; set $M=H(0)$ and $U(t)=\sum H_{ij}(t)$. The next-mark effects and recorded hazard obey
\begin{equation}\label{eq:cut}
 F_i=\int_0^\infty N_sJ_i(I)\,ds,\quad \sum_iF_i=I,\quad
 H_{ij}(t)=\ip{F_i}{N_tF_j},\qquad g=-\D I=\sum_iJ_i(I).
\end{equation}
Indeed, reversing the jump and no-count factors across the equilibrium pairing leaves the unnormalized past density $SF_iS$ at the first cut. Propagate the future effect through the silent interval and take the trace. The future-click event has probability one in the faithful state, so its effect is the identity on the support. In particular writing $\Gamma X=S^{1/2}XS^{1/2}$ identifies $M$ as the ordinary Hilbert--Schmidt Gram of the positive matrices $\Gamma F_i$. This same reflected-inner-product argument gives scalar reflection positivity for mirrored half-record events.

\begin{theorem}[Independent Poisson placement]\label{th:classes}
Let $M$ be a symmetric, nonnegative unit-mass table, with positive row sums $\mu_i$. Place the stationary Markov chain $P_{ij}=M_{ij}/\mu_i$ on an independent Poisson process of rate $\lambda>0$. Finite reversible realizability is equivalent to the following respective conditions.
\begin{enumerate}
\item For classical hidden states even under reversal and each physical mark fixed by reversal, $M$ is a Gram of nonnegative real vectors (completely positive matrix).
\item For a modular-covariant KMS instrument, $M_{ij}=\tau(E_i E_j)$ for a positive operator-valued measure (POVM) in a finite sum of matrix algebras with normalized trace functional $\tau$ (arbitrary block weights).
\item For a KMS instrument, $M_{ij}=\tr(X_iX_j)$ for complex positive semidefinite matrices (completely positive semidefinite matrix).
\end{enumerate}
The least classical cardinality in (1) and Hilbert dimension in (3) are the respective least factor sizes: number of nonnegative rank-one terms and size of the positive matrices.
\end{theorem}
\begin{proof}
At a time cut in the prescribed record the joint label table is $M$, since the clock and marks are independent. In a classical stationary rival let $q_i(x)$ be the chance of seeing $i$ next conditional on hidden state $x$. Time reversal identifies this with the previous-label distribution. Conditional past and future are independent, giving $M=\sum_x\pi_x q(x)q(x)^T$. Conversely any nonnegative-vector Gram can be written this way by normalizing each vector to mass one. At rate $\lambda$ use marked transition kernel $K_i(x,y)=q_i(x)\pi_yq_i(y)/\mu_i$. It is balanced in $x,y$, has stochastic sum, and always leaves the same conditional distribution after $i$. The ensuing mark probabilities are exactly $P_{ij}$ at every step.

Equation~\eqref{eq:cut} proves (3) necessary even if a rival has a non-Poisson internal clock. In case (2), modular covariance fixes every $F_i$ under rotations of $\rho$, so $\tr(\rho\,\cdot)$ is tracial on the resulting block algebra. For sufficiency in (3), put $S=\sum X_i$ on its support, $\rho=S^2$, $E_i=S^{-1/2}X_iS^{-1/2}$ and $\beta_i=SE_iS/\mu_i$. Then $\tr\rho=1$, $\sum E_i=I$, and
\[
 J_i(Y)=\lambda E_i\tr(\beta_iY),\qquad N_t=e^{-\lambda t}\id .
\]
These maps are completely positive, each $J_i$ is KMS self-adjoint since its pairing factorizes, and the total generator is stationary and unital. The next mark after $i$ follows $\tr(\beta_i E_j)=P_{ij}$. For (2) realize the tracial weights by a block-scalar density and use the same construction; each $E_i$ and $\beta_i$ commutes with $\rho$. The construction and necessity use opposite inequalities on the minimal size, proving equality.
\end{proof}
In the modular-covariant synthesis of (2), not for every KMS instrument in (3), the effects commute with the density. For a Gibbs density one may therefore diagonalize each $E_i$ jointly with $\rho$, separately for each label. In that basis a jump $a\to b$ has Kraus coefficient $\sqrt{\lambda e_{ia}p_b e_{ib}/\mu_i}$ multiplying $\ket{ib}\bra{ia}$. The reverse pair has rate ratio $p_b/p_a$, so reciprocal Bohr channels may be grouped by $i$. If the energies are nondegenerate, the covariant cut is classical. None of these converses applies to a general timed record from its static table alone.

\section{Two forbidden pairs and a tetrahedron}\label{sec:face}
Write the five labels $A,B,C,D,V$ in that order; set $w=(8,5,9,5,5)/16$, $a=3/4$, $b=3/2$, $\theta=4/5$. The same capital letters used as operators mean $F_i/w_i$, and $m_{ij}=M_{ij}/(w_iw_j)$. The face is defined by
\begin{equation}\label{eq:face}
 A+B=C+D=I,\qquad V=\theta(L-C),\quad L=aA+bB,\qquad m_{AB}=m_{CV}=0 .
\end{equation}
These are observable constraints: take Gram squared norms of the three affine residuals, expressing $I=\sum F_i$. Faithfulness lifts zero norm to operator identity. Each residual squared and each overlap is a nonnegative linear functional of $M$; components of positive weight cannot cancel violations.

\begin{theorem}[Exact face]\label{th:face}
The attainable cut tables satisfying \eqref{eq:face} are precisely the tetrahedron with three scalar vertices $W_+,W_A,W_B$ and one qubit vertex $W_*$. At a scalar vertex let $o_i$ be the scalar value of the raw operator at port $i$. Its table is the outer product of $(w_io_i)_i$ with itself. The three scalar triples $(A,B,C)$ are $(1,0,a),(1,0,0),(0,1,0)$ respectively. The fourth is
\begin{equation}\label{eq:star}
 W_*=\frac1{5120}\begin{pmatrix}1024&0&576&320&128\\0&100&90&50&80\\576&90&729&45&0\\320&50&45&225&160\\128&80&0&160&144\end{pmatrix}.
\end{equation}
Its realization always contains exactly the same active subsystem: up to unitary identification of the stationary support,
\[
 \rho=\rho_*\otimes\eta,\quad \rho_*=\diag(4/5,1/5),\qquad
 F_i=w_i\proj{u_i}\otimes I .
\]
Here $\eta$ is any faithful spectator state, and the ordered rays are $\ket0,\ket1,(\ket0+\ket1)/\sqrt2,(\ket0-\ket1)/\sqrt2,(\ket0-2\ket1)/\sqrt5$.
\end{theorem}
\begin{proof}
For positive matrices zero trace product means their supports are orthogonal. Thus $\Gamma A,\Gamma B$ are orthogonal and sum to $S$, giving complementary projections $A,B$ commuting with $S$. Similarly $\Gamma C$ and $\Gamma(L-C)$ split $T=SL$ orthogonally; hence $\Gamma C=TE$ for a projection $E$ commuting with $T$. It need not commute with $L$. On a $T=\kappa I$ eigenspace $S=\kappa L^{-1}$ and $C=L^{1/2}EL^{1/2}$. The condition $C\le I$ is $ELE\le E$, or $EAE\ge(2/3)E$ on its range.

This is a two-projection decomposition in the sense of Halmos \cite{halmos}. Diagonalize $EAE$ on $\operatorname{ran}E$. For each unit eigenvector $e$ with eigenvalue $y<1$, the vectors $Ae/\sqrt y,Be/\sqrt{1-y}$ form a pair; different eigenvectors give orthogonal pairs, and $y\in[2/3,1)$. Eigenvectors at one give rays of the scalar vertex $W_+$, while all unused $A$ or $B$ rays have $E=0$. On a pair the active state is $\rho_*$, its mass is $20\kappa^2/9$, and
\[
 C(y)=\begin{pmatrix}ay&\sqrt{ab\,y(1-y)}\\\sqrt{ab\,y(1-y)}&b(1-y)\end{pmatrix}.
\]
In the normalized table of a pair $m_{AC}=3y/5$, $m_{BC}=3(1-y)/10$, $m_{CC}=9/20$, with the $A,B$ Gram fixed. All other entries are affine functions of these by \eqref{eq:face}. At $y_0=2/3$ this is \eqref{eq:star}; the limit at $1$ is $(4W_++W_B)/5$. Thus $W_y=3(1-y)W_*+[1-3(1-y)](4W_++W_B)/5$. This is an identity of tables, not operators. Conversely direct sums give any mixture, using the reset synthesis of Theorem~\ref{th:classes}.

For any table $H$ in this span, use $h_{ij}=H_{ij}/(w_iw_j)$, $R_A=\sum_jH_{Aj}/w_A$ and $s_H=\sum H_{ij}$. The four linear coefficients are
\begin{equation}\label{eq:decode}
 x_*=10h_{BC},\quad x_+=(h_{AC}-2x_*/5)/a,\quad
 x_A=R_A-4x_*/5-x_+,\quad x_B=s_H-R_A-x_*/5 .
\end{equation}
This proves affine independence. For $M=W_*$ every block must have $y=2/3$; there are no scalar rays. The common paired bases give all the indicated effects and $\rho_*\otimes\eta$ after normalization.
\end{proof}

The ideal table has row masses $(2/5,1/16,9/32,5/32,1/10)$ and rank three. Figure~\ref{fig:cut} shows the table and the two rays. Its $C,V$ zero is orthogonality after weighting by the stationary state, not orthogonality of their unweighted rays. Here $S$ denotes the square root of the active density, or its tensor product with the square root of the normalized spectator density. The cross-axis reflection $2C-I$ has Wigner--Yanase information $\|[S,2C-I]\|_2^2/2=1/5$. Thus no modular-covariant realization exists; if a Gibbs interpretation is independently justified, the active modular gap is $\log4$. Five is the minimum alphabet for this \emph{one-cut} separation: at order at most four every doubly nonnegative table is completely positive \cite{laurent}, so it even has a classical realization. More general small-alphabet timed data may still distinguish the classes.

\begin{figure}[tbp]
\centering
\includegraphics[width=.94\linewidth]{figures/cut-and-rays.pdf}
\caption{A stationary cut and its geometry. The cells are $5120W_{*,ij}$, not transition probabilities conditional on the row. Rays for $C$ and $V$ are not perpendicular in the ordinary plane. Applying $S^{1/2}$ to both, then normalizing their lengths, makes them perpendicular: it is their weighted Gram entry that vanishes.}\label{fig:cut}
\end{figure}

For a biased family $1/2<p<1$, let $q=1-p$, $r=\sqrt{q/p}$, $z=p-q$, $\theta=2\sqrt{pq}$, $a=(1+r)/2$, $b=(1+1/r)/2$. Keep the four coordinate and diagonal rays and take $\sqrt q\ket0-\sqrt p\ket1$ as the fifth, with $w=2(1+z,1,1+\theta,1,1)/(5+z+\theta)$. The same Gram relations imply $ELE\le E$. At the prescribed table, $\tr(\rho AC)=p/2,\tr(\rho BC)=q/2$. Summing $\kappa^2\tr(E-ELE)$ over $T$-eigenspaces gives $(1-a)ap/2+(1-b)bq/2=0$. Each term vanishes; $EAE=(b-1)E/(b-a)$, so the paired diagonal entries of $C$ are both $1/2$. The two measured overlaps exhaust the $A$ and $B$ masses and leave no unused rays. The ratio of the active $S$ entries is $b/a=1/r$, proving the biased version. Neither endpoint is asserted.

\paragraph{A sharp on-face error.} Put $\alpha=10m_{BC}$, $d=1-\alpha$, and let $r_s$ be the actual stationary scalar mass. Positivity of the decomposition shows that $\alpha$ is the \emph{least} paired mass among realizations, not the actual mass, and $r_s\le d$ is attained by the vertex mixture. More precisely, $d-r_s=(20/3)\sum_{\rm pairs}\kappa^2(y-y_0)$. On retained paired blocks the normalized density is exactly $\rho_*\otimes\eta$ when $r_s<1$. In the \emph{unnormalized} retained stationary squared norm $\|X\|_{\rho,2}^2=\tr(\rho X^\dagger X)$,
\begin{equation}\label{eq:staticerr}
 \|C-C(y_0)\otimes I\|_{\rho,2}^2\le \tfrac7{20}(d-r_s).
\end{equation}
Indeed a pair contributes $\kappa^2[2e^2+\tfrac52(f(y)-f(y_0))^2]$ with $e=y-y_0$ and $f(y)=\sqrt{y(1-y)}$. Concavity and monotonicity give $\abs{f(y)-f(y_0)}\le\sqrt2\,e$; use $e^2\le e/3$. The constant is approached as $y\uparrow1$, even after dilution by exact pairs. For normalized retained error divide by $1-r_s$; for raw $D$ the same bound holds and for $V$ multiply by $\theta^2$, then by $w_i^2$ for physical effects. Removing and renormalizing the scalar sector costs trace norm $2r_s$. A tiny scalar ray can make the total dimension odd; near equality does not give a global tensor factorization.

\section{What the five lights force after a click}\label{sec:instrument}
\begin{theorem}[Active jump law]
At $W_*$ write $S_*=\sqrt{\rho_*}$ and $v_i=S_*u_i/\|S_*u_i\|$. There is a spectator no-count semigroup $n_t$ such that $N_t=\id_2\otimes n_t$. With $g_s=-n'_0(I)$ one has $J_i(I)=w_i\proj{u_i}\otimes g_s$. Every Schr\"odinger Kraus operator of $J_i$ is of the form
\[
 \sqrt{w_i}\ket{v_i}\bra{u_i}\otimes B_{i\gamma},
 \qquad \sum_\gamma B_{i\gamma}^\dagger B_{i\gamma}=g_s .
\]
The event-ordered labels form the stationary Markov chain $P_{ij}=W_{*,ij}/\mu_i$. If at any $h>0$, $0<U(h)<1$ and $U(2h)=U(h)^2$, the clock is independent Poisson with rate $-\log U(h)/h$.
\end{theorem}
\begin{proof}
Every future effect is excessive:
\[
 F_i-N_tF_i=\int_0^t N_sJ_i(I)\,ds\pos .
\]
Testing each term in a Kraus representation on a vector in $\ker F_i$ shows that each no-count Kraus preserves that kernel. The first two kernels at $W_*$ force block diagonality, the third forces the two diagonal blocks to coincide. Hence $N_t=\id_2\otimes n_t$ and differentiating the last equation gives $J_i(I)$. For a jump the support of $\sum K^\dagger K$ restricts each source to the ray $u_i$ times the spectator. KMS symmetry gives $J_{i*}(\rho)=SJ_i(I)S$; since $\rho$ is faithful, positivity of $\sum K\rho K^\dagger$ restricts every target to $v_i$ times the spectator. No invertibility of $g_s$ is needed.

Conditional on a realized past ending in $i$, almost surely, the output is $\proj{v_i}\otimes\zeta$ for a conditional spectator state. The next label $j$ at lag $s$ has density
\[
 w_j\abs{\langle u_j,v_i\rangle}^2\,\tr[\zeta n_s(g_s)].
\]
The first factor is $P_{ij}$ and the second integrates to one by integrating $-d n_s(I)/ds=n_s(g_s)$: $N_tI\downarrow0$ because the faithful stationary state has a next click almost surely. The stationary intensity of mark $i$ is $\tr(\rho J_i(I))=\mu_i\tr(\eta g_s)$. This proves the claim for the marks, not for all successive delays. Finally $U(2h)-U(h)^2=\|N_h I-U(h)I\|_S^2$. Equality makes $I$ an eigenvector of $N_h$. Real-spectrum injectivity of the exponential for $\D$ then gives $N_t I=e^{-\lambda t}I$, $g_s=\lambda I$. The conditional density factorizes into $P_{ij}\lambda e^{-\lambda s}$ for every history. A one-dimensional spectator with these jumps realizes the stated record.
\end{proof}
The derivation uses both the future effects and the faithful two-sided dynamics; rank-one effects alone would not determine a general instrument. The $C$ port prepares $v_C\ne u_C$, so its update is not projection onto the measured ray. A hidden two-state clock illustrates the residual freedom. Take rates $(1,4)$, time weights $(4/5,1/5)$, so the Palm weights are equal. Let each port either preserve or swap the clock state using Kraus factors $\sqrt{g_x}\ket{f_i(x)}\bra x$. Reciprocal flows balance since $\eta_xg_x$ is constant. The two gaps around a specified middle port have covariance $+9/64$ for a stay and $-9/64$ for a swap: their conditional means are $1,1/4$ in the same or opposite order. Both give the very same $H(t)=W_*[(4/5)e^{-t}+(1/5)e^{-4t}]$.

Nor is the scalar clock conclusion stable without a rate calibration. Add a fixed spectator sector of time mass $\varepsilon$ and rate $\lambda/\varepsilon^2$ to an ideal sector of rate $\lambda$. All five effects and $M$ are unchanged. At fixed $h$ the squared residual $\sum_i\|(N_h-e^{-\lambda h})F_i\|_S^2$ is $O(\varepsilon)$, but the fast fraction of typical events tends to one. This is a failure of generator or event-weight recovery, not a failure of the exact void test.

\paragraph{Static tracial exclusion.} For a tracial rival with the affine identities of \eqref{eq:face} but not necessarily its zero pairs, $A,B,C$ are contractions, $AB=BA\pos$, $V\le\theta bI$. It follows that
\[
 (b-1)m_{BC}\le (b-a)m_{AB}+\sqrt{(b/\theta)m_{BC}m_{CV}} .
\]
Indeed $\tau(BCV)/\theta=\tau(CBL)-\tau(BC^2)\ge(b-1)m_{BC}-(b-a)m_{AB}$. Inserting $C^{1/2},V^{1/2}$ and applying Cauchy--Schwarz bounds the absolute trace by $\sqrt{\theta b\,m_{BC}m_{CV}}$. For marginal-preserving pair replacement $(1-\varepsilon)W_*+\varepsilon\mu\mu^T$, the affine identities persist, the left side equals $0.05$ and the right side equals $0.12\varepsilon+\sqrt{0.03\varepsilon}$; $\varepsilon<0.0607908473$ suffices for rejection.

There is also a purely static test without exact affine relations. All five raw operators are bounded by $K=16/5$. In the tracial $2$-norm let $r_1,r_2,r_3$ be the norms of $\mbox{$A+B-I$}$, $\mbox{$C+D-I$}$, and $V-\theta(aA+bB-C)$. Set
\[
 e_A=2K(r_1+\sqrt{m_{AB}}),\quad e_B=r_1+e_A,\quad
 e_V=r_3+\theta(ae_A+be_B+r_2).
\]
Any tracial table satisfies
\[
 m_{BC}\le K e_B+r_2+
       (K\sqrt{m_{CV}}+K r_2+e_V)/[\theta(b-1)] .
\]
To see this, $\|A-A^2\|_2\le K(r_1+\sqrt{m_{AB}})$ from the first residual and $\|AB\|_2\le K\sqrt{\tau(AB)}$. Round $A$ to the spectral projection $A'$ at $1/2$, costing at most $e_A$, and set $B'=I-A'$. Clip $C$ to $C'\in[0,I]$; the excess above one on each eigenvector is at most the corresponding diagonal error of $C+D-I$, so this costs at most $r_2$. Put $V'=\theta(aA'+bB'-C')$. Then $\|C'V'\|_2\le K\sqrt{m_{CV}}+Kr_2+e_V$. Use $\tau(B'C'V')/\theta\ge(b-1)\tau(B'C')$ and $\abs{m_{BC}-\tau(B'C')}\le K e_B+r_2$. These estimates exclude the tracial closure near $W_*$ without promising off-face reconstruction.

\section{Four positive clock spectra}\label{sec:spectral}
\begin{theorem}[One-gap inverse]\label{th:clock}
A curve with $H(0)$ on the face is realizable in the trusted finite KMS class exactly when
\begin{equation}\label{eq:measure}
 H(t)=\sum_{v\in\{*,+,A,B\}} W_v x_v(t),\qquad
 x_v(t)=\int_{(0,\infty)} e^{-\lambda t}\,d\nu_v(\lambda),
 \qquad\sum_v\nu_v((0,\infty))=1 ,
\end{equation}
where each $\nu_v$ is a nonnegative finite atomic measure of finite support, possibly zero. All four are unique. For a \emph{specified} stationary first-order Markov-renewal target that is simple, has positive Palm holding times almost surely, finite positive mean gap and no event-free component, checking its one-gap curve this way is sufficient for its full law. There is no such conclusion for an arbitrary target.
\end{theorem}
\begin{proof}
For an arbitrary realization satisfying \eqref{eq:face}, excessivity forces each Kraus operator $K$ of $N_t$ to preserve $\ker A,\ker B$, hence $[K,A]=[K,L]=0$. The kernels of $C,V$ are $L^{-1/2}\ker E,L^{-1/2}\operatorname{ran}E$. Now one may cancel the common invertible $L^{-1/2}$, proving $[K,E]=0$. Thus $N_t$ is a bimodule map over the algebra $\mathcal B$ generated by $A,E,I$: $N_t(XYZ)=X N_t(Y)Z$ for $X,Z\in\mathcal B$. It need not be unital. In particular, $\D F_i=-F_i g$ and $J_i(I)=F_i g$.

For each isotypic central projection $Z$ of $\mathcal B$, the active algebra is $M_1$ or $M_2$ tensored with an identity. Since $T=SL$ belongs to the commutant, $\rho$ restricts to $p_Z \rho_Z\otimes\eta_Z$ by $S=TL^{-1}$. Equivalent copies at different $\kappa$ must be grouped; we did not prove $[K,T]=0$. The contribution to $H(t)$ is $W_Z f_Z(t)$, where $W_Z$ is its normalized active table and $f_Z(t)=\ip{Z}{N_t Z}$. Self-adjoint spectral calculus writes $f_Z$ as a sum of $e^{-\lambda t}$ with nonnegative weights $\|\Pi_\lambda Z\|_S^2$; subunitality excludes growth and $U(t)\to0$ excludes visible zero rates. Distributing every $W_Z$ among the vertices with the positive coefficients of Theorem~\ref{th:face} yields \eqref{eq:measure}. Positivity of generic matrix residues would not imply this positivity of the four decoded coordinates. Formula~\eqref{eq:decode} and independence of exponentials give uniqueness; all 25 entries must still satisfy the span identity.

Conversely give each vertex/atom its own block of stationary mass $\nu_v(\{\lambda\})$ and scalar hazard $\lambda$. Let $F_i$ have the indicated active block values and $N_tY=e^{-tg/2}Ye^{-tg/2}$. Define a \emph{global} reset for each label by
\begin{equation}\label{eq:reset}
 X_i=F_i g,\quad a_i=\tr(\rho X_i),\quad
 J_i(Y)=X_i\tr(\sigma_iY),\quad \sigma_i=SX_iS/a_i .
\end{equation}
Zero $a_i$ implies $X_i=0$ and that mark is omitted. These jumps are completely positive and KMS self-adjoint, the input hazards sum to $g$ and the generator is a stationary unital Lindblad generator. Since $-\D F_i=X_i$ and $N_tF_i\to0$, \eqref{eq:cut} holds.

With $J=-U'(0)=\tr(\rho g)$, occupation of the available cut positions in a Palm gap $G$ gives
\[
 H_{ij}(t)=J\,\E^{P}[(G-t)_+\one_{\{i,j\}}],\qquad
 Q_{ij}=-H'_{ij}(0)/J,\quad k_{ij}(t)=H''_{ij}(t)/J.
\]
Here $\one_{\{i,j\}}$ selects an ordered bounding pair. In general $-H'_{ij,+}(t)/J$ is its Palm gap tail and $H''_{ij}/J$ is a measure on $(0,\infty)$, not necessarily a density. A matching finite exponential curve is smooth, so its measure has the density $k_{ij}$ above. $Q$ is the typical-event pair table; to obtain a conditional kernel, divide $k_{ij}$ by the Palm probability of $i$. In the global reset construction the outgoing density after $i$ is $\tr(\sigma_i N_tX_j)$; multiplying by $a_i/J$ gives $\ip{X_i}{N_tX_j}/J=H''_{ij}(t)/J$. Thus the kernel and the stationary Palm label probabilities agree on present labels. This reproduces every word and waiting-time distribution for the specified Markov-renewal target, then its stationary version by occupation, including the specified mixing weights of closed classes.
\end{proof}
Zero Palm gaps cannot be added to this result: an iid mixture of a zero gap with probability $\delta$ and otherwise an exponential gap of rate $\lambda$ leaves $W_*e^{-\lambda t}$ as the stationary one-gap table for independent rigid Markov labels, but gives event intensity $\lambda/(1-\delta)$. Deterministic times miss empty gaps. The stay/swap example shows why even positive gaps do not remove the need for the renewal hypothesis in the full-law assertion.

If $p_v=x_v(0)$ and $q_v$ are the vertex coordinates of $Q$, then $Jq_v=\int\lambda\,d\nu_v$. Without calibration precisely $\supp q=\supp p$ is required for a pair of such simplex tables at fixed $J>0$: a single rate $Jq_v/p_v$ at each present vertex suffices (absent vertices are omitted). Given $0<l\le u$, a physical limit $lI\le g\le uI$ requires and suffices for $lp_v\le Jq_v\le up_v$ for these coarse data. Necessity is averaging of the actual bounded hazard within the types; the one-rate construction proves sufficiency. At fixed $\alpha=p_*$ and unspecified $J$, the attainable endpoints for $q_*$ are $l\alpha/(l\alpha+u(1-\alpha))$ and $u\alpha/(u\alpha+l(1-\alpha))$. Fitting both cut and Palm tables does not fit a supplied full curve.

\section{The smallest physical hazard ceiling}\label{sec:hazard}
\begin{theorem}[Calibrated inverse]\label{th:cal}
Given a curve satisfying \eqref{eq:measure}, some realization has $l I\le g\le u I$ ($0<l\le u$) exactly when each $\nu_v$ has support in $[l,\infty)$ and
\[
 \int(\lambda-l)(u-\lambda)\,d\nu_v\ge 0 .
\]
After the support test, the least attainable ceiling is the maximum over present vertices of $l+\int(\lambda-l)^2\,d\nu_v/\int(\lambda-l)\,d\nu_v$, taking $l$ for a pure floor atom. Unobserved transitions are unrestricted. If a required floor exceeds a visible pole, no choice of ceiling repairs it. An attainable ceiling need not bound the fitted poles from above.
\end{theorem}
\begin{proof}
On a central type $Z$, $G=-\D Z=Zg$ lies between $lZ$ and $uZ$. Applying $N_t$ and integrating the differential inequalities for $N_t Z$ gives $e^{-ut}Z\le N_t Z\le e^{-lt}Z$. The slow tail of the positive spectrum therefore has no atom below $l$. Its first two moments are $\ip ZG$ and $\ip GG$, so the integrated polynomial equals $\ip{G-lZ}{uZ-G}\ge0$ by positivity of the KMS pairing on positive pairs. Both conditions survive distribution to vertices. The second moment is generally not $\tr(\rho G^2)$.

For sufficiency work vertex by vertex. Remove any floor atom as a separate state of hazard $l$. Write the remaining masses $w_j>0$ at distinct positive shifts $d_j=\lambda_j-l$. With $B_0=\diag(d_j)$, $v_j=\sqrt{w_j}$ set $c=\|B_0v\|$, $e=B_0v/c$. This is a cyclic vector by the Vandermonde determinant. Orthogonalizing $e,B_0 e,\ldots$ with alternating signs gives a positive definite Jacobi matrix $B$ with strictly negative adjacent off-diagonals. In this basis $v$ has coordinates $h$ satisfying $Bh=ce_1$. All entries of $h$ are positive: for $\tau>\|B\|$, the Neumann series for $B^{-1}$ uses a nonnegative connected tridiagonal $I-B/\tau$. The equilibrium weights are $h_i^2$ and the scalar killed generator is
\[
 D_c=-\diag(h)^{-1}(B+lI)\diag(h).
\]
It has reciprocal nonnegative off-diagonals in the weighted pairing. Its rate of killing equals $l$ except at the first state, where it is $l+c/h_1=l+\sum_j w_jd_j^2/\sum_j w_jd_j$. The survival curve is $h^T e^{-t(B+lI)}h=\sum w_j e^{-\lambda_jt}$. A singleton or pure floor gives exactly the indicated limiting construction.

Use the off-diagonals $r_{ab}$ of $D_c$ as unobserved jumps $\sqrt{r_{ab}}I_{\rm active}\otimes\ket b\bra a$ on the respective blocks. Each gain has its reciprocal KMS adjoint by the reversible weights, and the loss operators commute with $S$. Add the loss $-\{g,\cdot\}/2$; the resulting no-count semigroup is completely positive and subunital, acts as $D_c$ on diagonal spectators and still has $\D F_i=-F_i g$. The global resets \eqref{eq:reset} then complete the physical instrument on the full algebra. This construction attains the moment ratio, not just a sequence tending to it.
\end{proof}
The scalar gateway mechanism has an earlier kinetic interpretation \cite{bruno}. For $M_k=\sum w_jd_j^k$, condition a reversible closed-state star on departure from its open hub: it enters $j$ with probability $w_jd_j/M_1$ and exits at $d_j$. Rank-one star-to-line equivalence gives a line with one gateway and the same closed dwell survival. The derivative at zero sets its gateway exit rate $M_2/M_1$. Stationary residual survival is the integrated dwell tail normalized by the mean, giving $\sum w_j e^{-d_jt}/M_0$, not the entrance-weighted mixture. Uniform extra killing restores $l$. Thus neither a one-gateway scalar realization nor Jacobi reconstruction \cite{deboor} is asserted to be new. The lower bound across quantum competitors and the observable four-coordinate assembly are the relevant claims.

For example, $S=\diag(2,1)/\sqrt5$, $K=\left(\begin{smallmatrix}1&2\\1&0\end{smallmatrix}\right)$, and $\D(Y)=K^\dagger YK-10Y$ define a KMS no-count spectator: $KS=SK^\dagger$, $\exp(t\D)$ is completely positive by its series, and $g=10I-K^\dagger K\pos$. Here $\tr(\rho g)=38/5$, $\ip gg=308/5$ but $\tr(\rho g^2)=312/5$. The poles $6,9,12$ have weights $5/9,16/45,4/45$. Figure~\ref{fig:hazard} separates the three rate scales. At floor $4$ the least ceiling $26/3$ is below both the actual top hazard $7+\sqrt5$ and the top pole $12$.

\begin{figure}[tbp]
\centering
\includegraphics[width=.94\linewidth]{figures/hazard-and-poles.pdf}
\caption{One clock curve, three notions of rate. Top: decay poles, labelled with their spectral weights. Middle: the two eigenvalues of $g$ in the displayed noncommuting realization. Bottom: with floor $4$, the least achievable ceiling across all realizations is $26/3$. The interval denotes a physical calibration, not a bound on the poles.}\label{fig:hazard}
\end{figure}
\section{What three elapsed-time samples can decide}\label{sec:grid}
Check the full span at $0,h,2h$, $h>0$, and mass one at zero. For each nonzero vertex triple $(a_0,b_0,c_0)=(x_v(0),x_v(h),x_v(2h))$, unrestricted realizability is equivalent to
\[
 a_0>0,\quad 0<b_0<a_0,\quad b_0^2/a_0\le c_0<b_0 .
\]
A missing coordinate has triple zero. These are the first two moments of $y=e^{-\lambda h}\in(0,1)$ after division by $a_0$. For mean $m$ and variance $\sigma^2>0$ choose $0<y_-<m-\sigma^2/(1-m)$ and $y_+=m+\sigma^2/(m-y_-)$. Weights of mean $m$ realize the desired variance; zero variance is a single node. For example take only the $*,B$ coordinates, successively $(1/2,1/2),(1/4,1/4),(1/10,9/50)$. Every snapshot is in the positive span and aggregate moments pass, but the $*$ variance is negative.

Under a physical calibration take $L_h=e^{-uh},R_h=e^{-lh}$. For each present coordinate the exact test instead is
\begin{equation}\label{eq:grid}
 L_ha_0\le b_0\le R_ha_0,\qquad b_0^2/a_0\le c_0
       \le (L_h+R_h)b_0-L_hR_ha_0 .
\end{equation}
On each type $L_hZ\le P=N_hZ\le R_hZ$; $\ip{P-L_hZ}{R_hZ-P}\ge0$ gives the upper bound, while spectral variance gives the lower. The bounds pass to the positive coordinates. Conversely mix a point mass at the required mean with endpoint masses of the same mean to realize every second moment between the bounds. The case $L_h=R_h$ is a single point. Thus spectral support in the calibrated window is sufficient to fit these three samples although not necessary for the full spectrum.

Already the next grid point can distinguish the two meanings. Two equiprobable states switch at rate $2$ in each direction and have click hazards $(4,1)$. The no-count matrix has diagonals $-6,-3$ and off-diagonals $2$, giving survival $0.9e^{-2t}+0.1e^{-7t}$. At $h=\log2$, any spectrum bounded above by $4$ would have nonnegative expectation of $(y-1/16)(y-1/4)^2$. The four samples give exactly $-6727/20971520$. They disprove the proposed spectral cap, \emph{not} the physical cap $4$. This is a distinction for initial equally spaced samples without slopes or other information.

With $m=Jq_v/p_v$ known the sharp pointwise envelopes are
\[
 e^{-mt}\le x_v(t)/p_v\le
 \frac{(u-m)e^{-lt}+(m-l)e^{-ut}}{u-l}\quad(l<u).
\]
The lower is Jensen. For a central type take $P=N_{s/2}Z$, $R=N_{s/2}G$; $\ip{R-lP}{uP-R}\ge0$ is $f''+(l+u)f'+luf\le0$. This inequality passes to the decoded curves. Compare with the homogeneous solution of the same initial value and slope using the nonnegative Green kernel $(e^{-lt}-e^{-ut})/(u-l)$. The constant-rate clock and the endpoint mixture attain the bounds. Interpolate at a single prescribed time by mixing them, not independently at all times.

\section{A robust mixed-label test away from the face}\label{sec:off}
A measured mixed coordinate need not even be nonnegative after applying a quadratic time filter. How far below zero can the $B,C$ upper localizer in \eqref{eq:grid} fall if the apparatus respects its hazard calibration but its static table only approximately meets the face? The following bound uses no limit on unobserved switching.

Use the real Hilbert space of Hermitian matrices with the Hilbert--Schmidt pairing, $s=S$, $f_i=\Gamma F_i$ and $T_h=\Gamma N_h\Gamma^{-1}$. Put $L=e^{-uh}, R=e^{-lh}$ in this section only. Then $T_h$ preserves the positive cone, is Hilbert self-adjoint, and has spectrum in $(0,R]$. Indeed $L I\le N_hI\le RI$ from order comparison, so positivity bounds its Hermitian operator-norm action by $R$; self-adjointness and the exponential give the spectral assertion. There is no lower spectral endpoint $L$. Set $K_L=T_h-L\id$, $K_R=R\id-T_h$. Both send $s$ to positive matrices but are not necessarily positive maps. Their Hilbert operator norms are bounded by $k_L=\max(L,R-L)$ and $k_R=R$. If $x$ is a positive multiple of a mark vector, then $0\le T_hx\le x$ and $-c_jx\le K_jx\le c_jx$, $c_j=\max(j,1-j)$.

\begin{lemma}[Nearly orthogonal positive parents]\label{lem:children}
Write $d(X)=\|X_-\|_2$ for distance from a Hermitian matrix to the positive cone. For $x,y\pos$, $-x\le X\le x$, $-y\le Y\le y$, $M=\|x\|_2$, $\delta=\tr(xy)$,
\[
 d(X)\le d(X+Y)+C_0(M\delta)^{1/3},\qquad C_0=\sqrt3/2^{1/3}.
\]
The exponent cannot be increased uniformly for these hypotheses.
\end{lemma}
\begin{proof}
For $t>0$, let $P$ project onto the positive spectral subspace of $tx-y$ and $Q=I-P$. Put $A_0=\tr(Qx^2)$ and $B_0=\tr(Py^2)$. Multiplying $Q(tx-y)\le0$ by $x$ under the trace and $P(tx-y)\ge0$ by $y$ gives $t A_0+B_0/t\le\delta$: the two right traces sum to $\tr(xy)$ since $Q$ commutes with $tx-y$ and $\tr(Q[x,y])=0$. Related weighted separation bounds follow by testing positive matrices $tx^2,y^2/t$ at exponent one half in quantum hypothesis testing \cite{audenaert}. Here the children may have either sign.

The order interval gives $X=x^{1/2}Ux^{1/2}$ with a Hermitian contraction on the support. Schatten H\"older yields $\|QX\|_2\le A_0^{1/4}M^{1/2}$ since $\tr[(QxQ)^2]\le A_0$. Thus $\|X-PXP\|_2^2\le 2M\sqrt{A_0}$. Compressing the order interval for $Y$ similarly gives $\|PYP\|_2^2\le B_0$. The latter part lives inside the $P$ block, orthogonal to $X-PXP$. The positive approximant $P(X+Y)_+P$ is within $d(X+Y)$ of $P(X+Y)P$. Consequently
\[
 d(X)-d(X+Y)\le (2M\sqrt{A_0}+B_0)^{1/2}
 \le (t\delta+M^2/t^2)^{1/2}.
\]
Optimize $t=(2M^2/\delta)^{1/3}$; the zero cases follow from orthogonal supports. For $0<\tau\le1$ take $x=\diag(1,\tau^2),y=Y=\diag(0,\tau)$ and $X=\tau\left(\begin{smallmatrix}1/4&1/2\\1/2&0\end{smallmatrix}\right)$. The order intervals hold and $X+Y\pos$, while $\delta=\tau^3$ and $d(X)=\tau(\sqrt{17}-1)/8$. The children here need not come from a shared physical propagator.
\end{proof}

Set $a'=f_A/w_A$, $b'=f_B/w_B$, $c'=f_C/w_C$ and $v'=f_V/(\theta w_V)$. The following are all observable:
\[
 r_0=\|a'+b'-s\|_2,\quad \delta_0=\langle a',b'\rangle,\quad
 r_1=\|c'+v'-a a'-b b'\|_2,\quad \delta_1=\langle c',v'\rangle .
\]
Select upper bounds $M_i$ for $\|f_i/w_i\|_2$ (always $\le1/w_i$) and put $\Phi_j(M,\delta)=c_j C_0(M\delta)^{1/3}$. Define
\begin{align*}
 E_{j,A}&=k_jr_0+\Phi_j(M_A,\delta_0),&
 E_{j,B}&=k_jr_0+\Phi_j(M_B,\delta_0),\\
 E_{j,C}&=k_jr_1+aE_{j,A}+bE_{j,B}+\Phi_j(M_C,\delta_1).
\end{align*}
\begin{theorem}[Necessary noisy three-delay test]\label{th:noisy}
Let $z_k=H_{BC}(kh)/(w_Bw_C)$ and $W={(L+R)}z_1-LRz_0-z_2$. For any upper bounds $n_{i,j}\ge\|K_j f_i/w_i\|_2$ (e.g.\ $k_jM_i$), every calibrated model obeys
\[
 W\ge-\mathcal E,\qquad
 \mathcal E=\min_{(j,k)=(L,R),(R,L)}
       [n_{B,j}E_{k,C}+n_{C,k}E_{j,B}].
\]
This necessary inequality does not assume any exact affine identities.
\end{theorem}
\begin{proof}
Both $K_j s$ are positive. Moving to $K_j(a'+b')$ costs at most $k_jr_0$ in distance. Lemma~\ref{lem:children} applied to the signed children in both orders bounds $d(K_ja'),d(K_jb')$ by $E_{j,A},E_{j,B}$ respectively. Positive coefficients add distances subadditively; moving from $aK_ja'+bK_jb'$ to $K_j(c'+v')$ then costs at most $k_jr_1$. The lemma again gives $d(K_jc')\le E_{j,C}$. The errors in the two splits add; no cube root is applied to the first split's error. Self-adjointness and \eqref{eq:cut} give $W=\langle K_L b',K_R c'\rangle=\langle K_R b',K_L c'\rangle$. Positive and negative parts imply $\langle X,Y\rangle\ge-\|X\|_2d(Y)-\|Y\|_2d(X)$, proving the bound.
\end{proof}

\begin{figure}[tbp]
\centering
\includegraphics[width=.94\linewidth]{figures/mixed-localizer.pdf}
\caption{An isolated mixed-label obstruction for $h=\log 2$ and the proposed hazard range $[1,3]$. Left: signs of the raw upper-localizer entries, with exact zeros shown. Right: all five diagonal entries and the raw $BC$ entry on a common scale. Only $BC$ and $CB$ are negative, each $-405/4194304$. The robust test in the text uses $W$, the raw $BC$ entry divided by $w_Bw_C$, not the bar height.}\label{fig:mixed}
\end{figure}

\paragraph{Using deterministic error bars.} Suppose each entry of the true $H(kh)$ lies within $\eta_k$ of a reported center $J_k$, simultaneously. For a projected estimate include its displacement in the radius. Write $d_0=e_A/w_A+e_B/w_B-\one$ and $d_1=e_C/w_C+e_V/(\theta w_V)-ae_A/w_A-be_B/w_B$ with coordinate vectors $e_i$. For the residuals let $m=0,1$; reserve $j=L,R$ for the two propagator bounds. Use the upper endpoints
\begin{align*}
 r_m^2&\le d_m^TJ_0d_m+\eta_0\|d_m\|_1^2, &
 \delta_0&\le(J_{0,AB}+\eta_0)/(w_Aw_B),\\
 \delta_1&\le(J_{0,CV}+\eta_0)/(\theta w_Cw_V),&
 M_i&=\min(1,\sqrt{J_{0,ii}+\eta_0})/w_i .
\end{align*}
For $n_{i,j}$ one may reduce $k_jM_i$ to the smaller of that value and
\[
 \sqrt{J_{2,ii}-2jJ_{1,ii}+j^2J_{0,ii}+\eta_2+2j\eta_1+j^2\eta_0}/w_i .
\]
If either defect $\delta_0,\delta_1$ or any squared norm above has a negative upper endpoint, the error box already excludes the model. Otherwise use the nonnegative roots in the bound. Rejection is justified if
\[
 W(J)+\mathcal E+(LR\eta_0+(L+R)\eta_1+\eta_2)/(w_Bw_C)<0.
\]
Equality is not a rejection. For center displacements and simultaneous radii of order $\varepsilon$ about exact face data the total allowance is $O(\varepsilon^{1/3})$, independent of dimension or a spectral lower bound on $\rho$. Use outward rounding for machine certificates. No probability coverage for these radii is supplied by this argument.

\paragraph{An isolated mixed-pair violation.}
Take $h=\log2$ and the proposed hazard window $[l,u]=[1,3]$. Put a quarter of the static mass on $W_*$, split equally between rates $5,1$; distribute the remaining mass equally over the three scalar vertices, all at rate $2$. This realizes an exact-face clock before imposing the cap. For $q(y)=(y-1/8)(1/2-y)$ the aggregate localizer is $147/8192>0$, but $W=-9/16384$. The five diagonal raw localizers in port order are
\[
 23/8192,\quad1375/2097152,\quad5103/8388608,\quad
 11175/8388608,\quad639/524288 .
\]
Substituting the four vertex tables gives precisely two negative raw upper entries: $BC$ and its transpose. For all 25 raw entries the first-step interval and lower second-moment inequalities pass. On this exact face these are necessary entrywise consequences of the positive vertex decomposition; they do not assert feasibility of every time sample or of the full curve. Figure~\ref{fig:mixed} shows the signs and sizes of the raw upper localizers. Exact rational evaluation with upward dyadic rounding certifies exclusion even if each of the three table centers moves by $10^{-10}$ per entry and has simultaneous radius $10^{-10}$: the combined allowance is below $0.000357$, versus $\abs W>0.000549$. The radii are deterministic bounds, not statistical precision attained by a finite recording. If instead all scalar mass is on $W_A$, the same $W$ is excluded at $10^{-9}$ radii and displacements, but not all diagonal tests pass. These tiny boxes are examples, not experimental specifications or optimal radii.

\paragraph{Why the allowance cannot simply be omitted.}
With two equal classical states $s=\pm1$, symmetric switching rate two and constant click hazard one, the killed generator has eigenvalues $-1,-5$. Set $F_i(s)=1/5+c_i s/40$ with $c=(-1,1,1,-1,0)$ and $X_i=-\D F_i=1/5+5c_i s/40$. The positive symmetric kernels $J_i(s,s')=X_i(s)X_i(s')/\sum_rX_i(r)$ complete the generator and reproduce these effects. Raw $H_{BC}(kh)=(1/25)2^{-k}+(1/1600)32^{-k}$, giving raw upper localizer $-9/327680$. Mix this clock with any exact-face constant-rate-one clock at weight $\gamma$ on the former. The resulting legal calibrated device has raw localizer $-9\gamma/327680$ arbitrarily close to the face, with bounded unobserved motion. No universal $o(\varepsilon)$ allowance follows. The gap between this linear obstruction and the cube-root upper allowance for physical clocks remains open.

\section{Interpretation}
The measurement required here is a passive label record, but the inference is conditional on a strong independent description of the detector. Channel-wise KMS symmetry does not require modular covariance. The rigid table $W_*$ actually rules it out: its $C$ effect fails to commute with the stationary density. The energy-exchanging example below is a different construction. The four measures describe one-gap observations, not a unique hidden generator. Individual atoms need not be microscopic hazards. No finite-data procedure for certifying all poles from noisy tails is implied, and no off-face synthesis follows from the mixed-entry inequality. Detector loss, uncertain channel parity, hidden bandwidth restrictions, or coincident events can change the inverse problem. A physical implementation with independently validated channel-wise symmetry remains a separate question.

\appendix
\section{Reversible records beyond the rigid vertex}\label{app:equilibrium}
\subsection{Five thermal ports, a parity cost and marked entropy}
A different five-label record comes from a maximally mixed qubit. For regular in-plane Bloch vectors $n_i$ at angles $2\pi i/5$, let $p_i=(I+n_i\cdot\sigma)/2$. The Hermitian jumps $\sqrt{2\lambda/5}\,p_i$ give a rate-$\lambda$ Poisson process with table $M_{ij}=(1+\cos(2\pi(i-j)/5))/25$. This pentagon matrix is an established cone example \cite{laurent}; here it is a record, not the rational table \eqref{eq:star}. For the pentagon adjacency $A_5$, $H_c=\one\one^T-2A_5$ is copositive: for a probability vector merge two nonadjacent masses onto the one with larger neighboring mass until a clique remains. Then the quadratic form for $A_5$ is at most $1/2$. The actual neighboring-pair mass is $2(1+\cos(2\pi/5))/5>1/2$, giving $v=-\langle H_c,M\rangle=(\sqrt5-2)/5$. The mark transition spectrum is $1,1/2,1/2,0,0$. The output is reversible; a negative relaxation mode or visible path asymmetry is not the witness.

Allow an involution $\vartheta$ of hidden states with invariant $\pi$ and channel-wise generalized balance. The least stationary mass on states moved by $\vartheta$ is
\[
 w_*(M)=1-\max\{\one^TC\one : C\text{ completely positive},
                   \ 0\le C_{ij}\le M_{ij}\}.
\]
Indeed $M=\sum\pi_x q(\vartheta x)q(x)^T$ contains a completely positive fixed-state part. The maximum exists by closedness and boundedness. Conversely factor that part into fixed states and each residual off-diagonal pair $R_{ij}=R_{ji}$ into exchanged states of weight $R_{ij}$ with $q=e_i,e_j$. Residual diagonal entries may be fixed (none remain at a maximum). The kernel $K_i(x,y)=q_i(x)\pi_y q_i(\vartheta y)/\mu_i$ is balanced under reversal of the edge and resets to the required law at every click. Thus \emph{any} symmetric table can be emulated if hidden parity is unrestricted. The pentagon gives $w_*=v$: the witness is a lower bound, and one can put total mass $v$ uniformly on directed neighbor pairs. For the remainder $1-v$ mix cyclic shifts of $(1/2,a',0,0,1/2-a')$. Each has neighbor mass $1/2$; choose $2a'(1/2-a')$ equal to the desired distance-two mass divided by $1-v$, giving $a'\simeq0.10030$. Cyclic symmetry fixes the table.

For time radius $T$ on each side include the no-event alternative. Write $q_x^\pm$ for the conditional next/previous label distributions and extend a symmetric copositive witness $H_c$ of entrywise magnitude at most one by a zero null row and column. Let $\sigma$ be the forward/reversed \emph{marked hidden path} relative entropy rate of an all-even finite stationary classical jump model. By data processing $\sum\pi_x D(q_x^-\|q_x^+)\le T\sigma$. With $m=(q^++q^-)/2,\ d=(q^+-q^-)/2$, the symmetrized product is $mm^T-dd^T$. Copositivity and Pinsker give
\[
 -\langle H_c,M_T\rangle\le\sum_x\pi_x\|d_x\|_1^2\le T\sigma/2 .
\]
For the Poisson pentagon this gives $\sigma/\lambda\ge0.0384568$ by maximizing $2v(1-e^{-x})^2/x$ at $e^x=2x+1$, $x>0$. With moved mass $w$ and $\vartheta$-invariant $\pi$, discarding nonfixed cuts costs at most $w$, yielding $w+T\sigma/2\ge-\langle H_c,M_T\rangle$ for physical reversal. It is not a heat bound without further local detailed balance. As a check a strictly positive classical emulator exists: $U_\varepsilon=(1-\varepsilon)I+\varepsilon\one\one^T/5$, $V_\varepsilon=P U_\varepsilon^{-1}$, $K_i(x,y)=(U_\varepsilon)_{xi}(V_\varepsilon)_{iy}$, $0<\varepsilon<5\min P_{ij}$. It generates the full law with finite marked entropy (about $1.3992$ per tick at $\varepsilon=0.16937$), not an optimum. Simply reporting the destination of a reversible transition does not preserve the physical label under reversal.

\subsection{Two thermal realizations and their different clocks}
Suppose the two orbital doublets $g,e$ are separated by energy $\Delta>0$. Use jumps $\sqrt{2\gamma_-/5}\ket g\bra e\otimes p_i$ and $\sqrt{2\gamma_+/5}\ket e\bra g\otimes p_i$ with $\gamma_+/\gamma_-=e^{-\beta\Delta}$. Group the reciprocal energy changes by port. Gibbs weights balance the two directions, with no net heat flux. The mark chain is the pentagon, but its independent alternating-exponential energy clock is not Poisson except at equal rates. In block $b$ of stationary weight $\pi_b$ and hazard $\gamma_b$, the capture factor for both marks within radius $T$ is $(1-e^{-\gamma_bT})^2$; use its stationary average instead of the Poisson capture factor.

For a finite-angle alternative take a Poisson stream of rate $\kappa$ of resonant two-level Gibbs ancillas at the same temperature with independent uniform ports. Couple the opposite-energy pair by $\exp[-i\vartheta(\ket{ge}\bra{eg}+\ket{eg}\bra{ge})\otimes p_i]$. It conserves bare energy; retain flips in both energy directions, recording their common port label rather than treating the sign as an additional observed channel. If $m_b$ is the chance of an opposite-energy ancilla in system sector $b$ and $d=1-\cos\vartheta$, the discarded no-flips act on the qubit, giving
\[
 \D_b(Y)=\kappa m_b[-dY+(d^2/5)\sum_i p_i Yp_i].
\]
Direct summation over the regular pentagon gives decay rates $r_b=\kappa m_b(d-d^2/2)$ for $I$ and $k_b=\kappa m_b(d-d^2/4)$ for in-plane Pauli matrices. Integrating the flip hazard $\kappa m_b\sin^2\vartheta\,p_i/5$ yields $F_i=(I+h n_i\cdot\sigma)/5$, $h=r_b/k_b$, for nonzero flip rate. Within $T$ the two terms acquire factors $1-e^{-r_bT}$ and $1-e^{-k_bT}$. The stationary table is $(1+h^2\cos(2\pi(i-j)/5))/25$; at $\vartheta=\pi/6$ the neighbor mass is $0.5151882>1/2$. The clock and angular contrast need not be independent. These models require the stated grouping and access to reciprocal events; they do not implement the noncovariant rigid detector or establish a cost-free readout.

\subsection{An eight-label witness and its hidden noncommutativity}
Another distinction uses the geometry of tilted Bell correlators, specifically the unit-tilt CHSH expression of Ac\'in, Massar and Pironio \cite{acin}. Distinctions between maximally and partially entangled spatial realizations also appear in \cite{vidick}. Here there are no separated parties. Put $z=\cos2\gamma=\sqrt{2/5}$, $s=\sin2\gamma=\sqrt{3/5}$, $S=\diag(\cos\gamma,\sin\gamma)$ and $\tan g=s$. Set $O_0=Z,O_1=X,O_{2,3}=\cos g\,Z\pm\sin g\,X$ for Pauli matrices, $E_{xa}=(I+aO_x)/8$, $a=\pm1$, $M_{xa,yb}=\tr(S E_{xa}S E_{yb})$. With $G_{xy}=\sum_{ab}M_{xa,yb}$, $m_0=4\sum_a a\mu_{0a}$ and $c_{xy}=16\sum_{ab}ab M_{xa,yb}$,
\[
 G_{xy}=1/16,\qquad B=m_0+c_{02}+c_{03}+c_{12}-c_{13}
       =z+2\cos g+2s\sin g=\sqrt{10}.
\]
In any tracial implementation put $U_x=4\sum_aF_{xa}$, $A_x=4\sum_a a F_{xa}$. The ideal group Gram and sum give $U_x=I$. Then $A_x$ are contractions and
$B\le\tau(A_0)+\tau|A_0+A_1|+\tau|A_0-A_1|\le3$. For the latter separately convex expression take extreme contractions, i.e.\ reflections, and split the two-projection algebra into scalar and paired blocks. The scalar bound is $3$, and on a paired block $A_0$ is traceless and the trace norms sum to at most $2\sqrt2$. Arbitrary block traces preserve the bound. For nonideal group masses use $\delta_x^2=16G_{xx}-8\sum_y G_{xy}+1$. Clipping $A_x$ gives a contraction within $\delta_x$ in tracial $2$-norm: an outlying eigenvalue violates $[-1,1]$ by at most the corresponding diagonal deviation of $U_x$, since $-U_x\le A_x\le U_x$. Consequently
\[
 B\le 3+\delta_0+
 \sum_{x\in\{0,1\},\,y\in\{2,3\}}(\delta_x+\delta_y+\delta_x\delta_y).
\]
Uniform pair replacement by the uniform distribution preserves group masses and excludes the tracial class below noise fraction $1-3/\sqrt{10}$.

For ideal group masses, the group identities lift in any KMS realization by faithfulness. Let $I_\rho(A)=\|[S,A]\|_2^2/2$. Compress the effects by $P_u=\one_{\rho\ge u}$ and integrate the forms $\tr(P_u A P_u B P_u)$ over $0<u<1$. This spectral-projection rounding is related to the tracial approximation in \cite{rounding}. It gives a tracial mixture on compressed spaces: weights $\operatorname{rank}(P_u)\,du$ sum to one and preserve one-point means. Relative to $\tr(SASB)$ the coefficients in the eigenbasis of $\rho$ differ by $\sqrt{p_ap_b}-\min(p_a,p_b)$. Cauchy--Schwarz bounds the bilinear error by $\|[S,A]\|_2\sqrt{\tr(\rho B^2)}$, also with arguments interchanged. The compressed contractions obey the tracial bound; paying twice for each of $A_0,A_1$ gives
\[
 I_\rho(A_0)+I_\rho(A_1)\ge (B-3)_+^2/16,
\]
and the same bound applies to $A_2,A_3$. For $k$ arbitrary original effects, their compressed tracial table belongs to $\T$, the set in Theorem~\ref{th:classes}(2). Summing the bilinear error, using $\sum_j\tr(\rho F_j^2)\le1$ and Cauchy--Schwarz twice, gives $\sum_i I_\rho(F_i)\ge\operatorname{dist}_1(M,\T)^2/(2k^2)$ in entrywise $\ell^1$. These are measures of hidden noncommutation, not estimates of extractable work. Finally the normalized circulant proportional to $I+(\sqrt5-1)A_5/2$ is doubly nonnegative but not in the closure of the positive-matrix Gram class \cite{frenkel,laurent}; independent Poisson placement gives its operational counterpart.

\section*{Reproducibility and disclosures}
The examples use finite-dimensional matrix algebra. Checks reconstruct the rational five-port table, sector identities, reset word probabilities, the thermal collision example, and the counterexample to clock stability. Exact-arithmetic reconstructions test 84 inverse-clock examples, 101 tilted tables, 100 marked resolvent entries, a noncommuting hazard and the cubic four-sample witness. An additional control constructs the mixed-entry and lawful near-face examples with rational arithmetic and outward root bounds; numerical matrix stress tests do not replace the proofs. No experimental or formal-proof validation is asserted. Mark Gladden directed the research and selection of the scientific problem. Astra 6.2 assisted with the underlying mathematical development, exposition and computational verification. Gemini Neon High provided an independent prepublication review. No claim of exhaustive independent human verification is made.

\end{document}